\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{update=false}{epstopdf}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp height threshold for pallet loading on long strips},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\res}[2]{\langle #1\rangle_{#2}}

\allowdisplaybreaks[2]
\title[A sharp height threshold for pallet loading]{A sharp height threshold for pallet loading\\ on long strips}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}
\begin{abstract}
Barnes proved that a modular lower bound on waste is attained on
sufficiently large rectangular boards for each fixed pair of coprime
tile sides. For variable sides \(4\le a<b\) we prove attainment on
every board of height at least \((3a-4)b+4\) and width at
least \(30a^2b\). For every \(a\ge5\) and \(b\equiv1\pmod a\),
lowering this height by one fails at arbitrarily large widths. The proof rules
out three vacant cells and gives packings one tile below the
bar bound. More generally the height threshold suffices on both
axes when the area is at least \(400a(ab)^2\). In these ranges
the optimum takes polynomial time in the binary input length.
A description of linear bit length also permits direct access to
any specified part of the construction. The verification uses
no enumeration of the tiles or of the intermediate steps.
\end{abstract}
\maketitle

\section{When is the modular bound attained?}

Given positive binary integers \(A,B,u,v,n\), can one place
\(n\) copies of a rectangle with sides \(u,v\) in an \(A\times B\)
rectangle? Each copy may be translated by any real vector and may
use either axis-parallel orientation. Interiors must be disjoint.
This is Problem~55 of the Open Problems Project \cite{TOPP}.
Even membership of the unrestricted decision problem in
\(\mathsf{NP}\) remains open \cite{Marenco}. A list with an
entry for each copy can be exponentially long in the input bit
length \(L\).

Divide all lengths by \(\gcd(u,v)\) and round the board dimensions
down. Denote the resulting tile lengths by \(a\le b\) and the
board dimensions, in either order, by \(W,H\). This preserves all
attainable counts. Indeed one can floor the two lower coordinates
of each scaled tile. Every true separating inequality and each
upper wall inequality is preserved, since all tile lengths are
integral. Scaling a packing back proves the converse. We work in
these normalized units throughout, using half-open unit cells
with indices starting at zero. Waste is the number of cells left
uncovered. Equal reduced tile sides give unit squares, and the
case \(a=1\) is the ordinary bar problem \cite{Barnes}. Assume
\(1<a<b\) below.

Write \(p=ab\), \(g=(a-1)(b-1)\), and
\(\res{z}{m}\) for the least nonnegative residue. For \(m=a,b\)
put
\[
 K_m=\min\{rt,(m-r)(m-t)\},\qquad r=\res{W}{m},\quad t=\res{H}{m}.
\]
Set \(D=\max(K_a,K_b)\) and \(K=D+\res{WH-D}{p}\).
Barnes \cite{Barnes} proved that \(K\) is a lower bound on
waste and that equality holds for sufficiently large \(W,H\)
for each fixed tile shape. Our question is how large the
dimensions need to be as the shape varies.

\begin{theorem}\label{main}
Put
\[
 H_0=\begin{cases}
           (3a-4)b+4 &\text{if }a\ge4,\\
           p+2g &\text{if }a=2,3 .
       \end{cases}
\]
The minimum waste is \(K\) if either of the following holds.
\begin{enumerate}
\item \(H\ge H_0\) and \(W\ge30ap\).
\item \(\min(W,H)\ge H_0\) and \(WH\ge400ap^2\).
\end{enumerate}
In both cases the original decision is equivalent to
\(np+D\le WH\). It takes polynomial bit time. A description of
\(O(L)\) bits suffices to verify a packing and locate any one of
its \(O(a)\) construction steps in polynomial bit time.
For each \(a\ge5\) and \(b\equiv1\pmod a\), there are arbitrarily large
widths with \(H=H_0-1\) for which the minimum waste is \(p+3\)
and \(K=3\).
\end{theorem}

For example, take tiles \(5\times6\). The threshold height is
\(70\). At height \(69\) and width \(97+30i\), for each
integer \(i\ge0\), the maximum count is \(222+69i\), one
below the modular upper bound. At the threshold,
no choice of residue can prevent attainment once the width
condition holds.

The earlier uniform construction in \cite[Theorem 1.1 and
Section 4]{Uniform} uses the conditions
\(\min(W,H)\ge10^{10}p\) and \(WH\ge 5\cdot10^{20}ap^2\).
The same work gives examples where both dimensions are of
order \(\sqrt a\,p\) and the modular bound fails. Thus one
cannot dispense with an area condition simply by choosing a
large absolute multiple of \(p\) on both axes. The present
argument retains the order of that area bound and determines
an exact height threshold on long strips for an
infinite family of shapes, even with unbounded aspect ratio. We make no assertion that the coefficient of
the area bound or the width bound is best possible.

Here is the idea of the proof. A band of tiles can stop at
any abscissa in one residue class. We prescribe moves of two
stacks of bands, one for each orientation. Both moves must
leave the same area vacant, and each must prepare the next set
of residues. In Section~\ref{sec:two} two lists of columns
supply those moves. The first construction needs height \(3p\).
Section~\ref{sec:cutoff} places certain gaps at two separate
positions, lowering the threshold to \(p+2g\), and proves
sharpness by examining the middle of three forced vacancies.
Section~\ref{sec:rows} joins several shorter runs. In
Section~\ref{sec:low} we lower the sufficient height by a further
\(2(b-a-1)\) for \(a\ge4\).

\subsection{The vacancy table}

For clarity we give the lower bound and the equality observation
used in the obstruction. For modulus \(m\) equal to either tile
side, let \(N_i,M_j\) count the columns and rows of residues
\(i,j\) modulo \(m\). The number of vacancies in each pair of
residues is of the form
\[
                          N_iM_j-U_i-V_j.
\]
In fact, a tile of height \(m\) covers the same number of cells
of column residue \(i\) in every row residue. A tile of width
\(m\) gives the transposed assertion. Sum these contributions
to obtain \(U_i,V_j\).

If both remainders \(r,t\) are positive, each axis has two
nonempty classes of residues according as its sample size
is large or small. The minima in the large--large and
small--small blocks sum to one more than the minima in the two
mixed blocks. To see this, take the maximum of each subtracted
term independently within its class. The terms cancel in the
difference of sums, and the two sample sizes on each axis differ
by one. By nonnegativity at least one same-size block has all
entries positive. Their sizes are \(rt\) and \((m-r)(m-t)\).
This gives the bound \(K_m\), trivial also when a remainder is
zero. At equality with a strict minimum, every entry of the
smaller block is one and every other entry vanishes. Finally,
waste is congruent to \(WH\) modulo \(p\), giving \(K\).
Since \(WH-np\) already has this congruence, comparison with
\(K\) is equivalent to comparison with \(D\).

A grid is a rectangle filled by a rectangular array of tiles,
all with one orientation. An explicit grid list can be verified
by checking the orientations, positive row and column counts,
containment, pairwise separation of the grid rectangles, and the
sum of the products of the counts. This needs no enumeration
within a grid. We shall also give a shorter certificate when
the number of grids is itself large.

\section{Simultaneous changes of two stacks}\label{sec:two}

All endpoints, phases, lengths and advances in the construction are integral.
We work on a strip of height \(H\), with a straight vertical left
wall. Horizontal tiles have width \(b\). For a tile of width \(m\)
write \(w_m=p/m\) for its height. A band consists of a positive
number of rows of one type, with a common start abscissa. Its
phase is that abscissa modulo \(m\). A free band has height
divisible by \(p\) and no prescribed phase.

We keep the unfilled part to the right of a list of such starts,
one for each band, the bands partitioning \([0,H)\). We may
advance a band horizontally to any subsequent abscissa with its
phase. A free band can advance by any length \(z\ge p\) using at
most two grids. Indeed the unique \(0\le j<a\) with
\(jb\equiv z\bmod a\) gives \(z=ia+jb\) with \(i\ge0\).
Thus we may switch a group of \(m\) rows to a free band, or
specialize such a band to a requested phase by advancing it.

An adjacent pair of different types can exchange levels at a
common end by the Chinese remainder theorem. The same holds if at
least one is free. A common cut can be chosen at most \(2p\)
beyond the largest start, allowing the free band an advance of at
least \(p\). The two regions to its right are empty. This exchange
has no waste.

\subsection{A gap between two abscissas}
Fix \(0<c,d\le b\). The aim is to leave a gap of width \(c\)
and height \(d\). For each \(m\in\{a,b\}\) choose an early phase
\(q_m\), the late phase being \(q_m+c\bmod m\). Denote the row
counts at these phases before the operation by \(e_m,l_m\)
and afterwards by \(e'_m,l'_m\), all in \([0,m)\). Require
\begin{align}
 w_m(e_m+l_m)&\equiv w_m(e'_m+l'_m)\equiv H\pmod m,\\
 w_m(e_m-e'_m)&\equiv d\pmod m.
\end{align}
At either end the bands occur from bottom to top in the order
early and late horizontal, early and late vertical, then free
space of the remaining height. Zero counts are omitted.
Call this the standard order. Write
\[
 E=ae_b+be_a,\quad L=al_b+bl_a,\qquad
 E'=ae'_b+be'_a,\quad L'=al'_b+bl'_a.
\]

\begin{lemma}\label{step}
Fix \(B\) divisible by \(p\). Use starts of the form \(B+r\), where
\(r\) is the phase in \([0,m)\), and start any free band at
\(B\). We call these starts the anchors at \(B\).
From these starts one can reach the output anchors at \(B+7p\)
with only the specified gap if
\[
 \max\{E+L,E'+L',E'+L+d,E+L'-d\}\le H.
\]
In particular this works whenever \(H\ge 3p\).
\end{lemma}
\begin{proof}
The four expressions are all congruent to \(H\) modulo \(p\)
by the two congruences. Each is at most
\(4p-2a-2b+b<4p\). This gives the last assertion.

Choose \(P=\max(E,E'+d)\), so
\(E\le P\le H-L\) and \(E'\le P-d\le H-L'\).
We use actual early height \(P\) on input and \(P-d\)
on output. Each excess above the specified early bands is
a nonnegative multiple of \(p\) and can be drawn from the free band.
The rest of that band is assigned to the late part.

Let \(r\in[0,p)\) have residues \(q_m\) in both moduli, and
let \(j\in[0,p)\) have residues \(q_b+c\) modulo \(b\) and
\(q_a\) modulo \(a\). Take
\[
        x=B+3p+r,\qquad y=x+c-2p,\qquad y'=x+c+p .
\]
First exchange the late horizontal and early vertical bands
at \(B+j\). This is at least both their anchors. Pass the early
free portion down through both late groups at their common end
\(y\). Indeed \(y\ge B+p\), and \(y\) has both late phases.
The free portion advances by at least \(p\). The order now
has all early bands below all late bands.

End the early bands at \(x\) and the late ones at \(x+c\).
All advances are compatible, including the early free advance
\(x-y=2p-c\ge p\). Use those same abscissas for the output
starts, again with the early bands below the late ones. In
\([x,x+c)\) the old late bands fill \([P,H)\) and the new
early bands start in \([0,P-d)\). This leaves exactly the
required gap.

On output pass the early free portion back up through both
late groups at \(y'\), and exchange late horizontal and early
vertical at \(B+6p+j\). Indeed \(x+c+p<B+6p\), and the early
free group advances by \(p+c\). Complete the runs to their anchors
at \(B+7p\), with both free portions ending there to merge.
The final advances of the free portions are at least \(p\).
All steps use a bounded number of grids. A group of height zero
may be retained in the ordering throughout with no tiles.
\end{proof}

\subsection{Processing columns}

Use independent lists of columns of gaps for the two moduli.
In each list a column has a width \(c\), a sign \(s\) and a
positive total height \(f\). All its pieces will have the same
width. A primary column has \(sf\equiv H\pmod m\).
A return column has \(f\equiv0\pmod m\).
The same initial phase \(z\) is prescribed for every row of that
type at the start of a column. In a primary column every row is
to end in phase \(z+sc\). In a return column it ends in phase
\(z\). For the first column take \(z=0\).
A phase of a type with zero rows need not be imposed.

For a piece of height \(d\), starting at height \(i\) within a
column, prescribe two counts. In phase \(z+sc\) use
\(\langle siw_m^{-1}\rangle_m\) rows. In phase \(z\) use
\(\langle(H-si)w_m^{-1}\rangle_m\). Take the same formulas at
\(i+d\) on output. If \(s=+1\), the early phase is \(z\).
If \(s=-1\), the early phase is \(z-c\).
These are exactly the two congruences in Lemma~\ref{step}.
At a column end the occupied phase is the one required, and the
total number of rows is again
\(t_m=\langle H w_m^{-1}\rangle_m\).
Thus forming a new column needs only to relabel the one nonempty
group. The ordering by early and late phases stays fixed during
each column. In particular one list can change columns in the
middle of a column of the other list.

For modulus \(a\), if \(c\equiv0\pmod a\), a third possibility is to take just one
piece of any height \(d\le b\). Both phases are then identical,
so merge the output bands, making any excess \(m\) rows free.
We use this only in the first step with phase zero.
The two groups thus have the same output anchor as the free band,
which they immediately precede in the standard order.

\subsection{A short common list}

For \(m=a,b\) take a sign \(s_m\in\{1,-1\}\) minimizing
\(D_m F_m\) where
\[
 D_m=\langle s_m W\rangle_m,\qquad F_m=\langle s_m H\rangle_m.
\]
Take the positive sign in a tie. Write \(K_m=D_m F_m\) and
let \(K\) be the least nonnegative integer congruent to \(WH\)
modulo \(p\) and at least \(\max(K_a,K_b)\).

\begin{theorem}\label{th:strip}
For \(H\ge 3p\) and \(W\ge 30ap\), the optimum waste is \(K\).
There is a construction with \(O(a)\) grids. The decision and
the optimum value take polynomial time in the input bit length.
\end{theorem}

\begin{proof}
The lower bound follows from the two bar bounds and the
area congruence. In the list for modulus \(m\) we wish to
process primary columns of total width \(D_m\) and height \(F_m\)
with sign \(s_m\). There are none if \(K_m=0\).
If \(F_m=0\), this is harmless even for \(D_m>0\) because
\(t_m=0\). The total gap area in each list is to be \(K\).

We first describe a split of the two primary widths.
Replace each width by zero if its product is zero.
Initially let \(R_m\) be these widths and take \(z=0\).
If \(0<F_b<a\) and both products are positive, set
\[
 h=\gcd(F_a,F_b),\quad u=F_a/h,\quad v=F_b/h,\quad
 z=\min\{\lfloor R_b/u\rfloor,\lfloor R_a/v\rfloor\}.
\]
One can also use \(h=1\) throughout. Reserve \(u\) primary columns of width \(z\) for \(b\)
and \(v\) of the same width for \(a\), omitting them if \(z=0\).
They have equal total area \(J=zuF_b=zvF_a\).
Subtract the reserved widths from the respective \(R_m\).
In all other cases put \(J=0\).
We now have
\[
 R_b<a\qquad\text{or}\qquad R_a F_a\le a F_b
\]
provided \(F_b>0\). Indeed in the split case either
\(R_b<u<a\) or \(R_a<v\le F_b\), and if \(F_b\ge a\)
we use \(R_a,F_a<a\).

Put \(G=a\max(0,\lfloor(R_b-a)/a\rfloor)\). Then \(G\le R_b\)
and \(0\le R_b-G<2a\). Whenever \(G>0\),
\((R_b-G)F_b\ge aF_b\ge R_a F_a\), so
\[
                    G F_b\le K-K_a .
\]
Also \(G F_b\) is divisible by \(a\).

Process the following lists in order, always ending the current
piece at the first column end in either list.
\begin{enumerate}
\item If \(G>0\), take the single gap \(G\times F_b\).
It is a primary column for \(b\) and uses the identical-phase
case for \(a\).
\item Use the reserved columns of width \(z\) if present.
The equality of total heights makes the two lists finish together.
\item Use width one. For \(b\) take \(R_b-G\) remaining primary
columns, followed by \((K-K_b)/b\) return columns each of height
\(b\). For \(a\) take \(R_a\) primary columns and one return column
of height \(K-K_a-G F_b\), omitted when zero.
The two lists have equal total height \(K-G F_b-J\).
All the divisions are integral. Take the positive sign for returns.
\end{enumerate}
The height of each piece is at most \(b\), because the list for
\(b\) has this property. Let \(N\) be the number of pieces. Then
\begin{equation}\label{eq:count}
                          N<17a/4 .
\end{equation}
Indeed the sign minimizing the product gives \(D_m+F_m\le m\),
by comparing the two products. Counting the reserved columns in
both lists and the remaining \(a\)-primaries gives at most \(a\)
columns altogether. If \(z>0\), this follows from
\(u+v+R_a\le F_a+D_a\). Otherwise only \(R_a\) counts.
The number of \(b\)-returns is strictly less than \(5a/4\), since
\(K-K_b<p+K_a\le p+a^2/4\). In the unit stage each piece
ends at least one column, and the last piece ends both lists.
So the optional \(a\)-return costs no additional piece in the
upper bound, also when both lists are empty. Including the initial
gap and the remaining \(b\)-primaries gives
\(N<1+a+5a/4+(2a-1)\), as asserted.

The initial row counts are \(t_a,t_b\). The remaining height
is a nonnegative multiple of \(p\). Each piece is implemented by
Lemma~\ref{step}. After the last piece the remaining prescribed
phases are \(W\bmod m\) by the primary widths, with zero rows
when the height residue vanishes. Finish with straight runs,
allowing at least \(p\) remaining width for the free band.
There is room since \(7N+1\le30a\) by \eqref{eq:count} and integrality.
The only waste is the stated list of gaps, whose sum is \(K\).

The width and height inequalities, the two products and the
rounding use only a bounded number of arithmetic operations
on integers of bit length linear in the input length.
The construction is proved for all inputs meeting these tests,
so comparing the count with \((WH-K)/p\) verifies the claim without
generating any piece. A grid list can be produced with a bounded
number of such operations and modular inversions per piece.
\end{proof}

\subsection{Height and width actually used}\label{sec:direct}

Put \(T=a t_b+b t_a\), where \(t_m=\langle H w_m^{-1}\rangle_m\).
Let \(N\) be the actual number of pieces in the paired lists.
The preceding construction works under the weaker conditions
\begin{equation}\label{eq:actual}
               H\ge T+2p,\qquad W\ge(7N+1)p.
\end{equation}
In particular \(H\ge3p\) suffices for the first inequality,
since \(T<2p\) and \(H\equiv T\bmod p\).

To see this, at each of the two ends of a step at least one
modulus is at a column boundary and has total row count \(t_m\).
For the initial exceptional piece of width \(G\), the \(b\)-list
has this property on both sides. Any other total is \(t_m\) or
\(t_m+m\). Hence the two unmixed expressions of Lemma~\ref{step}
are at most \(T+p\). If each modulus has count \(t_m\) at one
or both ends, the two mixed expressions are at most
\[
                 T + a(b-1) + b(a-1)+b < T+2p.
\]
Otherwise one modulus \(n\) has count \(t_n\) at both ends.
Write \(m\) for the other modulus. Both mixed expressions are at
most
\[
      2w_m(m-1)+2w_n t_n+b
         \le T+3p-2w_m-w_n+b < T+3p.
\]
Here \(w_n t_n\le p-w_n\), and \(w_m,w_n\) in some order
are \(a,b\). All four expressions are congruent to \(T\)
modulo \(p\), proving the claim.

\begin{proposition}\label{pr:access}
The values in \eqref{eq:actual} and the locations and sizes of all
grids of any one step can be computed in polynomial bit time,
without generating other steps. In particular the tests in
\eqref{eq:actual} certify the optimum with a description of
\(O(L)\) bits.
\end{proposition}
\begin{proof}
In each phase of fixed width, the two lists of internal and final
column ends consist of a bounded number of finite arithmetic
progressions. The progressions within each list are disjoint.
Count distinct ends up to a given height by summing the individual
counts and subtracting intersections from opposite lists. Each
intersection is empty or one progression on the common interval,
computed by the generalized Chinese remainder theorem. This gives
\(N\), and binary search gives any specified end and its predecessor,
using zero for the initial cut. Division gives the active column and
the height already used within it. The phase at the start of that
column follows by multiplication by the number of preceding primary
columns of each width. The two counts and the anchors in the lemma
now determine the entire step. A grid in the terminal part can be
located directly as well. In all free portions choose the least
nonnegative coefficient of \(b\) in the advancement as at the start
of this section. All indices, coordinates, counts and areas have
\(O(L)\) bits.
\end{proof}

\section{A shorter strip and a sharp cutoff}\label{sec:cutoff}

Write \(g=(a-1)(b-1)=p-a-b+1\). This is the conductor of the
nonnegative combinations of \(a,b\). We need only that every
integer \(z\ge g\) is such a combination. Indeed, in the argument
for free bands one takes \(j<a\) and \(jb\equiv z\bmod a\).
Then \(z-jb\ge1-a\), so this multiple of \(a\) is nonnegative.

\begin{theorem}\label{th:sharp}
The conclusion of Theorem~\ref{th:strip} holds already for
\[
                 H\ge p+2g,\qquad W\ge30ap.
\]
The same grid count and bit bounds hold, including direct
access. For every \(a\ge5\), at \(b=a+1\) the conclusion fails
for \(H=p+2g-1\) at arbitrarily large widths.
\end{theorem}

\subsection{Splitting one gap across two positions}

We prove the upper assertion using exactly the same lists.
Set \(M=2p-a-b=p+g-1\). Every early or late height in
Lemma~\ref{step} is at most \(M\). The two unmixed expressions
are at most \(2M<H+p\), hence at most \(H\) by congruence.
Similarly \(E+L'\le H+d\). We need only treat
\[
                       E'+L+d>H.
\]
The left side is congruent to \(H\) and less than \(H+2p\)
since \(d\le b\le p\), so \(E'+L+d=H+p\). Now
\[
         H-L=E'+d-p\le p-a<p,\qquad
         H-E'=L+d-p\le p-a<p .
\]
Consequently \(E=H-L\) and \(L'=H-E'\), leaving no free
portion at either end. Put
\[
        u=g,\quad v=H-p-g,\quad d_1=E-u,\quad d_2=L'-v .
\]
Both \(u,v\) are at least \(g\). The first difference is
positive by \(H-L\ge H-M\ge g+1\), and the second by
\(E'\le M<p+g\). The differences sum to \(d\).

Use the same two simultaneous residues \(r,j\) as in
Lemma~\ref{step}. Exchange the late horizontal and early
vertical bands at \(B+j\), so all early bands are below all
late bands. Put \(x=B+2p+r\). End the early groups at \(x\)
and the late ones at \(x+c\). Start the new early and late groups
at \(x+2p\) and \(x+2p+c\), respectively, again with early
bands below late ones. Undo the ordering exchange at \(B+6p+j\)
and continue to the output anchors \(B+7p\).
The order of the cuts follows from \(x+2p+c<B+6p\).
All advances to prescribed phases have the required divisibilities.

Between those two fronts fill the following rectangles.
\[
\begin{array}{c|c}
   \text{horizontal interval}&\text{vertical interval}\\\hline
    {}[x,x+2p) &[0,u)\\
    {}[x+c,x+2p)&[u,u+p)\\
    {}[x+c,x+2p+c)&[u+p,H)
\end{array}
\]
Each takes at most two grids, since its dimensions are a
multiple of \(p\) and a filling sum, in either order.
In the middle row of the table \(2p-c\ge p\).
The two unfilled rectangles have sizes \(c\times d_1\) and
\(c\times d_2\). Indeed the first lies over \([x,x+c)\)
between heights \(u\) and \(E\), the other over
\([x+2p,x+2p+c)\) between heights \(E'\) and \(u+p\).
Thus this step fits in the same width and loses exactly \(cd\).
The decision to split and the three fillings use polynomial
bit time. The terminal filling is unchanged. This proves the sufficient condition.
In particular all the steps can be used whenever
\[
   H\ge\min\{T+2p,p+2g\},\qquad W\ge(7N+1)p .
\]

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.87cm,y=0.72cm, every node/.style={font=\small}]
  \fill[blue!9] (0,0) rectangle (9,1.4);
  \fill[blue!15] (1.3,1.4) rectangle (9,4.6);
  \fill[blue!9] (1.3,4.6) rectangle (10.3,6);
  \fill[black!9] (-.85,0) -- (0,0) -- (0,2.1) -- (1.3,2.1) --
    (1.3,6) -- (-.85,6) -- cycle;
  \fill[black!9] (9,0) -- (11.15,0) -- (11.15,6) -- (10.3,6) --
    (10.3,3.9) -- (9,3.9) -- cycle;
  \foreach \X/\Y/\U/\V in {0/0/9/1.4,1.3/1.4/9/4.6,1.3/4.6/10.3/6}
      \draw[black!65] (\X,\Y) rectangle (\U,\V);
  \draw[thick] (0,0) -- (0,2.1) -- (1.3,2.1) -- (1.3,6);
  \draw[thick] (9,0) -- (9,3.9) -- (10.3,3.9) -- (10.3,6);
  \draw (-.85,0) -- (11.15,0) (-.85,6) -- (11.15,6);
  \draw[fill=orange!28] (0,1.4) rectangle (1.3,2.1);
  \draw[fill=orange!28] (9,3.9) rectangle (10.3,4.6);
  \node at (.65,1.75) {\(d_1\)};
  \node at (9.65,4.25) {\(d_2\)};
  \node at (4.5,.7) {\(2p\times u\)};
  \node at (5.15,3) {\((2p-c)\times p\)};
  \node at (5.8,5.3) {\(2p\times v\)};
  \draw[dashed,thin] (1.3,0) -- (1.3,1.4) (9,4.6) -- (9,6);
  \node[below] at (0,0) {\(x\)};
  \node[below] at (1.3,0) {\(x+c\)};
  \node[above left] at (9,6) {\(x+2p\)};
  \node[above] at (10.3,6) {\(x+2p+c\)};
\end{tikzpicture}
\caption{Splitting one gap. The grey regions are reached by the
incoming and outgoing bands. The three labelled rectangles tile.
The remaining two small rectangles have width \(c\). The drawing
exaggerates the size of the gaps.}\label{fig:split}
\end{figure}

\begin{example}\label{ex:shelves}
For \(W=1043\), \(H=83\) and \((a,b)=(5,7)\), we have
\(p=35\), \(g=24\), \(H=p+2g\), \(K=14\).
The four pieces have a common width of one. In the second step
\(B=245\), \(x=343\), \(d=2\), and
\((E,L,E',L')=(25,58,58,25)\). Thus \(E'+L+d=118\).
In Figure~\ref{fig:split} the two outer heights are \(24\)
and the gaps are the unit cells at \((343,24)\) and
\((413,58)\). The four steps together give \(2473\) tiles.
\end{example}

\subsection{The middle vacancy}

The obstruction uses only three vacancies. To allow both orders of
the sides, call a tile of width \(v\) and height \(u\) horizontal
and the other type vertical. The letters \(u,v\) now denote normalized sides and need not
be in increasing order.

\begin{lemma}\label{lem:three}
Let \(u,v\ge5\), \(s\in\{1,-1\}\), \(\kappa\ge1\) be integers
with \(3\kappa<u\) and \(\kappa v\equiv s\bmod u\). Take
\[
 H=(3u-4\kappa)v+s,\qquad W=Qv+3s,\qquad
 Q\equiv-4\kappa\pmod u,\qquad Q\ge 1 .
\]
If \(W\ge v\), the two bar bounds are both three and
\(WH\equiv3\bmod uv\). No packing leaves waste three.
\end{lemma}
\begin{proof}
Modulo \(v\) the paired residues are \(3s,s\), and modulo
\(u\) they are \(-s,-3s\). Thus both products are strict
minima, giving the bar bounds and the congruence. Suppose that
three cells are vacant after flooring.

By the vacancy table in Section~1, the three vacancy columns \(x_1<x_2<x_3\), indexed
from zero, have distinct residues modulo \(v\). They lie in the
following classes.
\[
\begin{array}{c|cc}
 s & x_i\bmod v & x_i\bmod u\\\hline
 1 & 0,1,2 & u-1\\
 -1 & v-3,v-2,v-1 & 0
\end{array}
\]
Their pairwise distances are at least \(u\), and neither wall
column contains a vacancy. For the negative sign use that the
listed residues modulo \(v\) exclude zero, and \(W-1\equiv
v-4\bmod v\). For the positive sign use the residues modulo \(u\).

In a column \(x\), write \(h(x)\) for the total number of
horizontal tiles and \(v(x)\) for the vertical count. Attach
a subscript \(j\) to count only tiles with starting abscissa
of residue \(j\) modulo their width. Let \(z(x)\) denote the
number of vacancies there. The height equation is
\[
                  u h(x)+v\,v(x)=H-z(x).
\]
For either orientation of width \(m\) and height \(w\), let
\(C_j(x)\) denote the corresponding subscripted count. With
brackets for truth values, one has
\begin{equation}\label{eq:prefix}
\begin{split}
 w C_j(x) \equiv {}& H[j=0]
   -\sum_{t=0}^{x}z(t)[\res{t}{m}=j]\\
   &+\sum_{t=0}^{x-1}z(t)[\res{t+1}{m}=j]\pmod m .
\end{split}
\end{equation}
In fact only the count with \(j=\res{x}{m}\) can change from
column \(x-1\) to column \(x\). At this cut the other orientation
contributes a multiple of \(m\) to the height equation. Thus the
change in \(wC_j\) at the cut is \(z(x-1)-z(x)\) modulo \(m\).
All starts in column zero have phase zero. Summing proves the
formula, which applies to arbitrary vacancy sets.

Consider each of the two full columns adjacent to \(x_2\),
and write \(i=1,2\) for the number of preceding vacancies.
The height equation and \eqref{eq:prefix} give
\[
      v(x)\equiv u-3\kappa,\qquad v_0(x)\equiv u-3\kappa+i\kappa \pmod u .
\]
Indeed \(H\equiv-3s\bmod u\) and \(v^{-1}\equiv s\kappa\bmod u\). For
\(s=1\) each preceding vacancy contributes one to the right side at phase zero
upon exit. For \(s=-1\) each contributes minus one upon entry.
As \(v(x)\ge v_0(x)\) and \(v(x)<3u-3\kappa\), we obtain
\[
 v_0(x)=u-3\kappa+i\kappa,\quad v(x)=2u-3\kappa,\quad
 h(x)=t=\frac{(u-\kappa)v+s}{u},\quad 0<t<v.
\]

All horizontal tiles at \(x_2-1\) have one phase. For \(s=1\),
take \(j=\res{x_1+1}{v}\), and for \(s=-1\) take
\(j=\res{x_1}{v}\). This is nonzero in either case. Formula
\eqref{eq:prefix} gives \(u h_j(x_2-1)\equiv s\equiv ut\bmod v\).
Since \(h_j(x_2-1)\le t<v\) and \(\gcd(u,v)=1\), it equals \(t\).

For \(s=1\), only the phase-zero vertical count can change on
exit from \(x_2\), and that count is unchanged on entry.
It increases by \(\kappa\) on exit, so \(v(x_2)=2u-4\kappa\).
The height equation forces \(h(x_2)=v\). Every horizontal tile
there persists to \(x_2+1\). Otherwise its right edge would be
\(x_2+1\), so it would also cover \(x_2-1\) and have phase
\(\res{x_2+1}{v}\), different from \(j\). This contradicts
\(h(x_2+1)=t<v\).

For \(s=-1\), only the phase-zero vertical count can change on
entry to \(x_2\), and that count is unchanged on exit.
It increases by \(\kappa\) on entry, so \(v(x_2)=2u-2\kappa\).
It follows that \(u h(x_2)=(u-2\kappa)v-2 < ut\).
But every horizontal tile at \(x_2-1\) persists to \(x_2\),
as its phase is not \(\res{x_2}{v}\). This too is a contradiction.
\end{proof}

\subsection{A packing one below the upper count}

\begin{proposition}\label{prop:twin}
Let \(a\ge5\), \(b\equiv1\pmod a\), \(b>a\), and
\(Q\equiv-4\pmod a\), \(Q\ge3a-4\). The optimum waste on
\[
                 (Qb+3)\times((3a-4)b+1)
\]
is \(ab+3\), attainable in at most twelve grids. The same optimum waste holds, with at most fourteen grids, on
\[
                 (Qb+1)\times((3a-4)b+3).
\]
\end{proposition}
\begin{proof}
For the first board apply Lemma~\ref{lem:three} with \(s=1\) and \(\kappa=1\).
For the second take \(u=b,v=a,s=-1\) and \(\kappa=(b-1)/a\). Indeed if
\(Q=3a-4+ia\), then
\[
   Qb+1=(3b-4\kappa+ib)a-3,\qquad (3a-4)b+3=(3b-4\kappa)a-1 .
\]
The area congruences now give the lower bounds on waste.

For the first packing put \(U=(a-1)b+1\).
Begin from the bottom with a horizontal group of height \(U\),
a vertical group of height \(R=(a-2)b\), and another of
height \(P=(a-1)b\). All starts are zero.
In an exchange of a horizontal group of height \(u\) with
an adjacent vertical group of height \(v\), take the old ends
\(x,x+\delta\), respectively, and the new starts \(x+\delta,x\).
Advance in whole tiles to the old ends. For \(\delta>0\) the two
vertical groups occupy opposite ends of the common height in
the intervening strip. For \(\delta<0\) the two horizontal
groups do so. Thus the condition \(\delta(u-v)\ge0\)
suffices, and this quantity is the cost.

Move the horizontal group up past both vertical groups with
shifts \(1,3\), respectively. Divide it into two parts of
heights \(a,U-a\) from the bottom and move each in turn down
past the group of height \(P\) with shift \(-1\).
Both heights are at most \(P\).
Take the successive abscissas \(x\) to be
\[
 (a-1)b,\qquad (2a-4)b+1,\qquad
 (3a-6)b+4,\qquad (3a-5)b+4 .
\]
The successive horizontal ends have phases \(0,1,4,4\) modulo
\(b\) and the vertical ends have phases \(0,0,-3,-2\) modulo \(a\).
The starts and ends are ordered. In particular the last two
vertical runs of the group of height \(P\) have widths \(b-1\)
and at least \(b-1\). Both horizontal parts finish in phase
three and both vertical groups in phase \(-1\), so all finish
at \(W\). The total cost is
\[
               (b+1)+3+2P-U=ab+3.
\]
There are three initial grids, at most two additional grids per
exchange, and one more from splitting the horizontal group.

For the second board transpose the first packing with
\(Q=3a-4\) and add a strip of width \(iab\).
The height is \((b-3\kappa)a+(2a-1)b\), so this strip takes at
most two grids.
\end{proof}

For \(b=a+1\) the second height is exactly \(3ab-3a-b=p+2g-1\), completing
Theorem~\ref{th:sharp}. The first height, divided by \(ab\),
is \(3-4/a+1/(ab)\). The factor three is therefore necessary
even for unbounded ratios \(b/a\), allowing arbitrarily large
width thresholds depending on the tile sides.

\section{Running several parts of the construction in parallel}
\label{sec:rows}

The preceding proof needs width proportional to \(Np\). There are
instances on which \(N\) is large while the height would allow
several independent runs. We now show how to use the height for
that purpose. The reversed stacks in our proof play the role of
the inverse words in \cite[Section 4]{Uniform}. Here we can give
all cuts directly, including the cuts that join successive runs.

\begin{proposition}\label{prop:parallel}
Put \(R=T+2p\) and suppose \(2\le k\le N\). Let
\(\ell=\lceil N/k\rceil\). If
\[
                 H\ge R+5p(k-1),\qquad W\ge (7\ell+7)p ,
\]
there is a packing of waste \(K\). An arbitrary step and an
arbitrary join can each be given as a bounded number of grids
in polynomial bit time. The total number of grids is \(O(N)\).
\end{proposition}

\begin{proof}
Divide the steps into consecutive segments of length \(\ell\),
except possibly for a shorter final segment. This uses
\(k'=\lceil N/\ell\rceil\le k\) rows, numbered from zero.
In row \(i\) use the active interval \([5ip,5ip+R)\) on the
vertical axis. Run the segment there from anchors at \(B=3p\).
The height \(R\) suffices by \eqref{eq:actual}. Indeed the entire
sequence of steps is unchanged upon replacing \(H\) by \(R\),
since \(R\equiv H\bmod p\) and every choice in the column lists
depends only on residues. Every nonfinal segment ends at anchors
at \(C=B+7\ell p\).

Consider a boundary between two consecutive segments. List the
positive prescribed bands at this boundary in standard order,
from bottom to top. There are \(r\le3\) such bands because one
column has just ended. If the first step used \(G\), merge
coincident vertical groups there and transfer any excess to the
free band as before. The first step's output and the next input
then have identical prescribed bands. More generally, at any
boundary, omitting zero groups and relabelling the group of a
completed column gives exactly the prescribed bands for the
next step. Each band has height \(f_j\) strictly between zero
and \(p\), width type \(m_j\) and phase \(q_j\). Put \(A=\sum_j f_j\).
Then \(T\le A\le R\), with \(A\equiv R\bmod p\).

In the space of height \(5p-R\) separating the active intervals,
put the complementary bands, in reverse order and immediately
below the upper interval. The complement of band \(j\) has
the same width type and phase and height \(p-f_j\). The unused
height below these complements is
\[
                    (5-r)p-R+A\ge0 ,
\]
a multiple of \(p\). It is free. The complements will run from
the insertion cuts on the left to the cancellation cuts on the
right, across all step regions.

\smallskip
\noindent\emph{Insertion.}
On the left the complementary bands and their mates in the
upper interval form a block of height \(rp\). At first it is
free. Visit the matched pairs from the outside in, starting
with the top prescribed band and its complement. For pair
number \(d=1,\ldots,r\) in this order, of phase \(q\), use
the cut \(dp+q\). Advance the still free inner block to this
cut. Separate the two outside bands of the block and continue
with the middle, whose height is again a multiple of \(p\).
Every free advance is at least \(p-b+1\ge (a-1)(b-1)\).
The upper bands can continue to \(B+q\) since \(r\le3\).
The complements continue to \(C+dp+q\), a compatible cut
of the same phase.

\smallskip
\noindent\emph{Cancellation.}
On the right the mates of the complementary bands now come
from the lower active interval. The free height between the
two groups is \(R-A\) from that interval and
\((5-r)p-R+A\) from the space above it. Advance this middle
part, of height \((5-r)p\), from \(C\). Use the same order
of pairs, now from the inside out, meeting at \(C+dp+q\).
At each cut the two matching bands and the middle part become
a single free band. The lower prescribed band reaches that cut
from \(C+q\). The free advances are again at least \(p-b+1\),
including the final advance to \(W\), since \(W\ge C+4p\).
If \(r=0\), the entire part is already free.

\smallskip
The free height below each set of complements is filled straight
from zero to \(C\). The free top of each noninitial active
interval is filled to \(B\) on the left. At the very bottom
the initial state has phase zero, so the prescribed groups
and the free part can all advance to \(B\). At the top the
last segment can finish as in the strip proof since its ending
anchors are based at or before \(C\). Any remaining height at
the top of the board is divisible by \(p\) and is free across
the entire width. These descriptions partition the spaces
between runs and both margins. They leave precisely the waste
of the steps. Each join uses a bounded number of grids, and
its data are obtained by looking up the first step of the
upper segment. A segment index and the position within it
come from one division. This proves the access claim by
Proposition~\ref{pr:access}.
\end{proof}

\begin{corollary}\label{cor:400}
If
\[
          \min(W,H)\ge p+2g,\qquad WH\ge400ap^2 ,
\]
the optimum waste is \(K\), with the same direct access and
bit bounds.
\end{corollary}
\begin{proof}
Take \(W\ge H\). If \(H<9p\), then \(W>30ap\) and
Theorem~\ref{th:sharp} applies. Otherwise \(R<4p\) and
\[
      k=1+\left\lfloor\frac{H-R}{5p}\right\rfloor\ge2,\qquad
      H<(5k+4)p .
\]
We have \(W\ge\sqrt{400a}\,p>14p\). If \(N\le1\), the
single run suffices. If \(2\le N\le k\), use \(N\) rows.
For \(N>k\), suppose \(W<(7\ell+7)p\). As
\(\ell\le1+(N-1)/k\), setting \(X=WH/p^2\) gives
\begin{align*}
 X &<7(N-1)(5+4/k)+14\sqrt X\\
   &<49(17a/4-1)+14\sqrt X .
\end{align*}
But \(X-14\sqrt X\) is increasing for \(X\ge400a\), and
\(400a-280\sqrt a\ge49(17a/4-1)\) for \(a\ge2\).
For instance \(280\sqrt a\le100(a+2)\) by squaring.
This is a contradiction. Apply Proposition~\ref{prop:parallel}.
\end{proof}

The single-row test and the parallel test can be made in either
order of the board axes. In the latter test take the largest
allowed \(k\) up to \(N\), which minimizes \(\ell\).
A certificate consists of the normalized dimensions in the
chosen orientation, the normalized tile lengths in increasing
order, and a bit indicating the permutation of the board axes.
Recompute those lengths and check the permutation against the
five original inputs. Compute \(N\) by Proposition~\ref{pr:access}.
Check the appropriate inequalities and \(np+K\le WH\).
The certificate has \(O(L)\) bits. All arithmetic, including
modular inversion and the searches for individual pieces,
takes polynomial bit time. The described layouts prove soundness
without a loop over steps. They prove completeness throughout
the stated ranges because \(K\) is a lower bound on waste for
every packing. Extra tiles can always be discarded.

\begin{example}\label{ex:big}
Let \(M=2^j\) with \(j\ge5\), \(a=M^2\), \(b=2a+1\),
and \(W=H=20Mp+a\). Here \(K_b=a^2\), \(K_a=0\) and
\(K=a^2\). The unit-width stage has \(a\) columns of height
\(a\) in the \(b\)-list and one return of height \(a^2\) in
the other list. Thus \(N=a\). The row height in the parallel
construction is \(R=2p+a\), and one may take \(k=4M\),
\(\ell=M/4\). Both the number of rows and the number of steps
in a row are exponential in the bit length. The certificate
still gives the exact count and permits direct access even
to a join between two specified consecutive rows.
\end{example}

\section{A cutoff depending on the longer side}\label{sec:low}

We can lower the sufficient height further when the sides differ
by more than one. We retain \(p=ab\), \(g=p-a-b+1\) and put
\(f=g-1\), \(M=p+f\).

\begin{theorem}\label{th:low}
Let \(a\ge4\). The conclusion of Theorem~\ref{th:sharp} concerning
attainment, grid count and direct access holds for
\[
                 H\ge(3a-4)b+4,\qquad W\ge30ap .
\]
For \(a\ge5\) and every \(b>a\) congruent to one modulo \(a\), the height one
lower fails for arbitrarily large widths by Proposition~\ref{prop:twin}.
\end{theorem}

We need only prove sufficiency in the interval
\begin{equation}\label{eq:low}
       (3a-4)b+4\le H<p+2g,\qquad W\ge30ap .
\end{equation}
In particular \(H>2p\). We may also assume \(H<T+2p\)
by \eqref{eq:actual}. Since \(H\equiv T\bmod p\) and \(T<2p\),
we have \(H=T+p\). We adjust the lists to control steps of height one. In the ordinary lists
choose the sign giving the larger \(F_a\) in any tie for
modulus \(a\). This preserves all previous estimates. Thus if
\(F_a=1\) then \(D_a\le a-2\).

\subsection{The choice of lists}

Write \(H=(3a-4)b+t\), with \(t\ge4\).
We use a different pair of lists precisely when the chosen sign for \(b\),
denoted here by \(\epsilon\), satisfies
\begin{equation}\label{eq:alternate}
  b=ha+\epsilon,\qquad t=sa+3\epsilon,\qquad
  1\le s\le h-1
\end{equation}
for integers \(h,s\). Thus \(h\ge2\).
\begin{enumerate}
\item If \(\epsilon=1\), then \(F_b=sa+3\). Match a single positive \(b\)-primary of
width \(D_b\) with three negative \(a\)-primaries of that width
and respective heights \(1,sa+1,1\).
\item If \(\epsilon=-1\), then \(F_b=(h-s)a+2\). Match a single negative \(b\)-primary of
width \(D_b\) with two positive \(a\)-primaries of that width
and heights \(1,(h-s)a+1\).
\end{enumerate}
In either case omit the stage at zero width. Follow it, if
\(e=(K-K_b)/b>0\), by one positive \(b\)-return of width \(e\)
and height \(b\), matched with one negative \(a\)-primary of
the same dimensions. The width \(e<5a/4\) is at most \(b\)
since \(h\ge2\). All primary height congruences hold since
\(H\equiv-\epsilon\bmod a\), \(b\equiv\epsilon\bmod a\).
Both lists have total area \(K\). The terminal phase for modulus
\(a\) is \(W\bmod a\) because multiplication of the total signed
primary width by \(H\) gives \(K\equiv WH\bmod a\) and
\(\gcd(H,a)=1\). The signed primary width for \(b\) is unchanged. There are at
most four steps.

\subsection{When one cut does not suffice}

At both ends of every step at least one modulus is at a column
boundary, contributing at most one nonempty group of that type.
For the step of width \(G\) this holds for modulus \(b\).
The unmixed heights \(E+L,E'+L'\) are therefore at most \(T+p=H\),
as in Section~\ref{sec:direct}. If each of the two moduli has
total count \(t_m\) at some end, both mixed expressions are less
than \(T+2p\) and Lemma~\ref{step} applies. Otherwise the same
modulus \(m\) is at a boundary at both ends and the other
modulus is at neither boundary. In this case we have
\[
        E+L=E'+L'=H ,
\]
since the count at the other modulus exceeds its least
representative by exactly its modulus at both ends.

Suppose a mixed expression exceeds \(H\). At most one can
do so since their sum is \(2H\). By congruence and
\(2M+b<4p\) it equals \(H+p\). There are two cases.
We denote the case by \(\sigma\) and define two deficiencies
\(A_0,B_0\) as follows.
\[
\begin{array}{c|c|cc}
\sigma&\text{equality}& A_0&B_0\\ \hline
 +1&E'+L+d=H+p&M-E'&M-L\\
 -1&E+L'-d=H+p&M-E&M-L'
\end{array}
\]
Both deficiencies are nonnegative combinations of \(a,b\), being differences
from the maximum counts \(b-1,a-1\) in the two orientations.
Therefore
\begin{equation}\label{eq:def}
              A_0+B_0=2b-2a-t+\sigma d.
\end{equation}
Both heights subtracted from \(M\) in the table exceed \(p\),
since each is at least \(H+p-b-M>p\). In particular both
orientations have positive counts there. In modulus \(m\)
the nonempty group is consequently late on input and early
on output if \(\sigma=1\), and early on input and late on output
if \(\sigma=-1\). Put \(w=p/m\), \(j=m-t_m\). It follows from
the congruences of Lemma~\ref{step} that
\begin{equation}\label{eq:both}
     wj\equiv \sigma d\pmod m,\qquad
     A_0,B_0\ge w(j-1).
\end{equation}
In particular, if \(d=1\) or \(2\), we must have
\begin{equation}\label{eq:tiny}
         m=a,\quad j=1,\quad a\mid A_0,\quad a\mid B_0,\quad
         b\equiv\sigma d\pmod a .
\end{equation}
Indeed \(m=b\) would imply \(aj\ge b+\sigma d\), since \(a>d\).
But \(2b+2\sigma d-2a>2b-2a-t+\sigma d\).
For \(m=a\), the right side of \eqref{eq:def} is less than
\(2b\), forcing \(j=1\). The groups of height a multiple
of \(b\) in the two high parts are then maximal.

\subsection{Two placements of the central rectangle}

A filling sum means a nonnegative combination of \(a,b\). For
every integer \(z\), exactly one of \(z,f-z\) is a filling sum.
Indeed write \(z=ia+jb\) uniquely with \(i\) integral and
\(0\le j<a\). The corresponding coefficients for \(f-z\)
are \(-1-i,a-1-j\). The sign of the first coefficient decides
representability in either expression.

Suppose \(d\ge2\). We claim that one can choose an integer
\(0<k<d\) such that neither
\begin{equation}\label{eq:twoholes}
                  A_0-\sigma k,\qquad B_0-\sigma(d-k)
\end{equation}
is a filling sum. It suffices to try \(k=1,2\), omitting \(2\) if \(d=2\).

For the first expression every forbidden residue of \(k\)
modulo \(a\) comes from a possible coefficient of \(b\)
between zero and \(\lfloor U/b\rfloor\), where \(U=A_0\)
for the plus sign and \(U=A_0+d\) for the minus sign.
Define \(V\) similarly using \(B_0\). For either expression
a prescribed coefficient of \(b\) determines one residue
modulo \(a\). The two lists of forbidden residues have
combined length at most
\[
                 2+\lfloor U/b\rfloor+\lfloor V/b\rfloor .
\]
They respectively include zero and \(d\) modulo \(a\), since
\(A_0,B_0\) are filling sums. We bound the extra restrictions.

If \(d<a\), then \(U+V=2b-2a-t+d<2b\). At most one
extra residue is forbidden. For \(3\le d<a\), neither \(1\)
nor \(2\) equals zero or \(d\) modulo \(a\), so one works.
If \(d=2\), \eqref{eq:tiny} applies. Either expression at
\(k=1\), if representable, would be congruent to zero or \(b\)
modulo \(a\). But both are congruent to \(-\sigma\), different
from zero and \(2\sigma\) modulo \(a\) for \(a\ge4\).

Suppose \(d\ge a\) and the boundary modulus is \(m=b\).
Each deficiency has the form \(a(j-1)\) plus a nonnegative
multiple of \(b\), since the width-\(b\) count is \(t_b=b-j\)
in both high groups. Denote the two coefficients of \(b\)
by \(r_1,r_2\). Write \(aj=\rho b+\sigma d\). Substitution
in \eqref{eq:def} yields
\[
                b(2\rho+r_1+r_2)=2b-t-\sigma d.
\]
For the plus sign \(\rho\ge0\) since \(d\le b\), so
\(\rho=0\) and \(r_1+r_2\le1\). Thus \(d=aj\), and
\(a(j-1)<b\). There is at most one extra forbidden residue,
and zero and \(d\) coincide modulo \(a\). For the minus
sign \(\rho\ge1\). As \(d\le b\), we have \(\rho=1\) and
\(r_1=r_2=0\), giving \(U=V=b-a\). There is no extra
forbidden residue. In both cases \(1\) or \(2\) works.

Finally, with \(m=a\) both endpoints must be \(a\)-boundaries
and neither can be a \(b\)-boundary. Hence the piece is one
entire column for \(a\). This cannot be a return, which would
leave the group in the same place. In the ordinary lists an
\(a\)-primary has height less than \(a\). In the alternative
lists the only possible case with \(d\ge a\) is the middle
piece with \(\epsilon=1\), \(d=sa+1\). Here \(\sigma=1\).
The incoming late and outgoing early counts for \(b\)
both equal \(b-h\), since the progress before the step and
the height remaining afterwards both equal one, and
\(a^{-1}\equiv-h\bmod b\). Thus \(A_0=B_0=(h-1)a<b\).
Taking \(k=2\) works since \(d\equiv1\bmod a\).

We use the same cuts \(x,x+c,x+2p,x+2p+c\) as in the
two-position construction of Section~\ref{sec:cutoff}. The bottom
and top rectangles have width \(2p\) with the same horizontal
intervals as before. Their respective heights are
\[
 u=f-A_0+\sigma k,\qquad v=f-B_0+\sigma(d-k).
\]
These are filling sums by \eqref{eq:twoholes}, and \(u+v=H-p\).
For the plus sign \(E=u+d-k\), \(E'=u+p-k\). Fill the central
height \(p\) across \([x+c,x+2p)\) as before. For the minus sign
\(E=u+p+k\), \(E'=u-(d-k)\). Fill the central height \(p\)
across the longer interval \([x,x+2p+c)\). In each case the
central rectangle tiles, and the two remaining holes have
heights \(k,d-k\), each of width \(c\). All anchor advances
outside these rectangles are unchanged.

\subsection{Steps of height one}

If \(d=1\) and a mixed expression is too large, \eqref{eq:tiny}
gives \(b=ha+\sigma\), \(h\ge2\). Indeed \(b=a+1\) leaves
no height in \eqref{eq:low}. Write
\[
         A_0=\alpha a,\qquad B_0=\beta a,\qquad
         t=sa+3\sigma,\qquad \alpha+\beta=2h-2-s .
\]
These equalities follow from \eqref{eq:def}, and \(s\ge1\)
since \(t\ge4\). In the alternative lists every piece of height one has an end
at a \(b\)-boundary, which is impossible by \eqref{eq:tiny}.
We consider the ordinary lists. Both ends are boundaries for \(a\).
The switch between the two groups requires an entire primary
of height one in that list. A positive return would have
the same group at its two ends, and the exceptional step of
width \(G\) has a boundary for \(b\). Within the stage of
constant width, the \(a\)-primaries start first, and their
number is at most \(D_a\le a-2\). Thus the progress \(i\)
within the current column for \(b\), before this step,
satisfies \(0\le i\le a-3\).

For \(\sigma=1\), use the incoming count \(l_b=b-1-\beta\).
For \(\sigma=-1\), use the incoming count \(e_b=b-1-\alpha\).
The formulas of Section~\ref{sec:two} give the following
congruences for \(i\) modulo \(b\).
\[
\begin{array}{c|cc}
 &\text{positive }b\text{-column}&\text{negative }b\text{-column}\\\hline
 \sigma=1&-a(1+\beta)&-a(1+\beta+s)-3\\
 \sigma=-1&a(1+\alpha+s)-3&a(1+\alpha)
\end{array}
\]
All factors in parentheses lie between one and \(2h-1\).
For the diagonal entries the condition \(0\le i\le a-3\)
forces the factor to be \(h\), and \(i=1\). Indeed
\(i+a(1+\beta)\) in the top left, or \(a(1+\alpha)-i\)
in the bottom right, must be a positive multiple of \(b\)
strictly less than \(2b\). The off-diagonal entries are
impossible. In the top right \(i+3+a(1+\beta+s)\) is a positive
multiple of \(b=ha+1\) less than \(2b\), but \(3\le i+3\le a\).
In the bottom left \(a(1+\alpha+s)-(i+3)\) is a positive multiple
of \(b=ha-1\) less than \(2b\), with the same obstruction modulo
\(a\). The diagonal entries in particular require \(s\le h-1\).

If the column sign in a diagonal entry is the sign chosen for
\(b\), these parameters require the alternative lists
\eqref{eq:alternate}, a contradiction.

There is one detail concerning positive returns in the ordinary
lists. In the top left entry of the table the current positive
\(b\)-column might be a return despite a negative primary sign.
Then \(s\le h-1\) and \(F_b=(h-s)a-2\ge a-2\).
The negative sign requires \(D_b>0\). A reserved stage has no
returns. If a positive width was reserved, then \(F_b<a\),
\(F_a=1\) and \(F_b=a-2\). Reserving even one unit of width
uses all possible \(a\)-primaries since \(D_a\le a-2\).
Otherwise at least one \(b\)-primary remains in the unit stage
after removal of \(G\), and it lasts at least \(a-2\) units of
height. The \(a\)-primaries are over before a return can start.
The bottom right entry has no such issue because all returns are
positive. This finishes the construction. All changes require
only boundedly many arithmetic tests and preserve direct access.
The height assertion in the area bound also follows with this
lower cutoff, since the proof for \(H\ge9p\) is unchanged.

In this range too the actual width test
\(W\ge(7N+1)p\) suffices, using the number \(N\) for the
chosen lists. The height and residue tests choose those lists
before the width test. Thus no search for a feasible decomposition
is needed.

\begin{example}
For \((W,H,a,b)=(9003,138,5,12)\), the second step has
\(c=1,d=2\) and
\((E,L,E',L')=(40,98,98,40)\). The plus case fills a central
rectangle of width \(119\). Its two unit gaps are at
\((588,39)\) and \((708,98)\). For \((9762,147,5,13)\)
the second step again has \(c=1,d=2\), now with
\((E,L,E',L')=(102,45,35,112)\). This time the minus case
fills a central rectangle of width \(131\) and leaves unit
gaps at \((636,101)\) and \((766,35)\).
\end{example}

\begin{example}
For \(a=5,b=11\) the cutoff in Theorem~\ref{th:low} is \(125\).
Take \(W=49512=4501b+1\). Both boards below satisfy the
width condition and the numerical area inequality.
\[
\begin{array}{c|rrr}
H & K & \text{minimum waste} & \text{maximum count}\\ \hline
124 & 3 & 58 & 111626\\
125 & 15 & 15 & 112527
\end{array}
\]
The first line follows from Proposition~\ref{prop:twin} and
the second from Theorem~\ref{th:low}. Increasing the width by
any multiple of \(55\) preserves both waste values.
\end{example}

\section{Scope}

Theorem~\ref{main} follows from Theorem~\ref{th:sharp},
Proposition~\ref{prop:twin}, Corollary~\ref{cor:400} and Theorem~\ref{th:low}.
The sharpness assertion refers to attainment of a bound. The
obstruction itself gives a short decision for a family of
boards on which that bound fails. It gives no lower bound
on the size of certificates for arbitrary boards.

There remain inputs outside the sufficient conditions on both
axes. In particular the prefix formula constrains the numbers
of active tiles in each phase, but does not show that specified
counts are realizable in a common vertical order. The column lists target the modular lower bound on waste.
Even on boards where it is attained, we have no proof
that such lists can always be realized in the available space.
The unrestricted complexity question remains open.


\begin{thebibliography}{99}

\bibitem{Uniform}
N. Abdul-Hadi, \emph{Uniform waste bounds and short certificates for
pallet loading}, preprint, 19 December 2026,
\href{https://github.com/nazeeh111/open-mathematics/blob/869758de7dda0ad4ab777067025ae8e913f2ccb4/problems/14-pallet-loading/pallet.tex}{revision \texttt{869758d}}.

\bibitem{Barnes}
F.~W. Barnes, \emph{Packing the maximum number of \(m\times n\) tiles in
a large \(p\times q\) rectangle}, Discrete Math. \textbf{26} (1979),
93--100. \href{https://doi.org/10.1016/0012-365X(79)90115-8}{doi:10.1016/0012-365X(79)90115-8}.

\bibitem{TOPP}
E.~D. Demaine, J.~S.~B. Mitchell and J.~O'Rourke (eds.),
\emph{The Open Problems Project}, Problem 55, Pallet loading,
\url{https://topp.openproblem.net/p55}, accessed 19 December 2026.

\bibitem{Marenco}
J. Marenco, \emph{Column (and row) generation algorithms for the pallet
loading problem}, Discrete Optim. \textbf{59} (2026), 100927.
\href{https://doi.org/10.1016/j.disopt.2025.100927}{doi:10.1016/j.disopt.2025.100927}.

\end{thebibliography}
\end{document}